\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Testing tree tensor networks and learning quantum spectra}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  How many copies reveal whether a pure state has Schmidt rank at most $r$ across every edge of a tree? At each fixed rank, both one-sided and two-sided testing cost order $h^{1-1/r}/\varepsilon^2$ copies for trace distance $\varepsilon$, where $h$ counts distinct nonvacuous cuts. This holds for each choice of local dimensions with a nonempty far promise. Thus a square root suffices at rank two, but rank three already requires a two-thirds power.

We determine the worst-case cost for arbitrary bond dimensions with perfect completeness. For bounded, possibly unequal ranks we also give the sharp cost with a cap above the largest rank on the number of copies measured together. The hardest group of edges can change with the cap. The lower bound survives any fixed quantum memory between measurements.

For mixed states, a single weak Schur measurement tests proximity to rank $r$ at the optimal copy order, even with fixed relative tolerance and no dimension bound. The same diagram estimates approximation errors at every rank. The underlying transform also gives optimal sorted spectrum estimates under forward chi-squared and relative entropy, fixed higher Renyi divergences and squared Hellinger loss. We count copies without an efficiency claim.

\end{abstract}

\section{Can a longer chain hide more entanglement?}
An edge of a quantum network on a tree separates the sites into
two groups. Suppose the Schmidt rank across each such cut must
be at most $r$. How many copies reveal a violation when the state
is at trace distance at least $\varepsilon$ from every valid state?
Even for qubits the wiring matters. Here are the orders for fixed
$r$ and $0<\varepsilon\le1/4$ on $n$ sites as $n$ grows.

\begin{center}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{l|ccc}
& $r=1$ & $r=2$ & $r=3$\\ \hline
Path & $1/\varepsilon^2$ & $\sqrt n/\varepsilon^2$ & $n^{2/3}/\varepsilon^2$\\
Star & $1/\varepsilon^2$ & all states pass & all states pass
\end{tabular}
\end{center}
A star cuts off one qubit at a time, so its edge ranks never exceed
two. A path has many places to hide a defect. Section~\ref{sec:5}
counts these places and answers the constant-rank questions of
Lovitz and Lowe~\cite{ll}. The path case is matrix product state
testing~\cite{swtest}. To see what one cut can hide, start with its
reduced state.

\subsection{One extra eigenvalue or a cloud of dust?}
Take a state whose largest $r$ eigenvalues carry mass $1-t$.
All remaining mass might sit in one eigenvalue, or in a million
tiny eigenvalues. In both cases the distance to rank at most $r$
is $t$. A test based only on the size of the next eigenvalue
sees very different problems. Learning every eigenvalue instead
would introduce an arbitrary dimension cost.

For the tree results at constant rank, start with the theorem on the price of never rejecting a member. It uses the leaf bound from the preceding subsection of the tree proof. The following spectral estimates allow errors on both sides. The last section prices two-sided testing under a cap on joint measurements.

\begin{statementblock}{Theorem}{summary}{Copy complexity}

Write \(b(r,t)=r^2/[t\log^2 r\max\{1,t\log^2 r\}]\). At a fixed success probability strictly between one half and one the following worst-case copy costs have order \(b(r,t)\) for large \(r\) and small \(t>0\).

\begin{itemize}
\tightlist
\item
  In arbitrary dimension, distinguish distance at most \((1-\eta)t\) from distance at least \(t\) to rank at most \(r\), for fixed \(0<\eta\le1\) and trace distance.
\item
  In dimension \(r\), learn the sorted spectrum to forward chi-squared error \(t\).
\end{itemize}

One weak Schur measurement suffices in each case.

\end{statementblock}

\subsection{Why the same rate?}
Weak Schur sampling measures the partition labelling the permutation
symmetry sector of the copies. Its output is a Young diagram, a list of
decreasing row lengths summing to the number of copies. We use it to
estimate the cosine transform of the square roots of the eigenvalues.
For learning we smooth and transport these square roots. For testing we
skip reconstruction and estimate capped sums directly. Readers interested
only in testing can go from the transform bound in Section~\ref{sec:1} to Section~\ref{sec:2}.

We compare with one-sided rank tests~\cite{owtest}, empirical
diagrams~\cite{owlearn,ow} and earlier spectrum estimators~\cite{pttw,pstw}. Bakshi, Singh and Tan~\cite{bst} obtain optimal
total variation loss and ask whether the measurements can be simplified.
Wang~\cite{wang} gives the lower bounds we use, including the two
regimes for rank testing. The crossover for rank at $t=1/\log^2 r$
is the crossover for learning at root error $\sqrt t$.

On a tree we use the reduction of Lovitz and Lowe~\cite{ll} to edge
cuts. For growing rank we use a small error probability on each edge.
For fixed rank the separate errors are too costly. We combine all
cuts into a single witness for a measurement independent of the input.
A pair of rotated grids gives a matching lower bound even when the
measurement may reject some valid states.

\subsection{What if copies arrive in small groups?}
Lovitz and Lowe~\cite[Sections 1.3 and 6]{ll} ask about the cost
of bounding the number of copies measured together. Above the bond
dimension we obtain matching orders at fixed rank even allowing
errors on members, in the worst case over local dimensions.
A hidden basis can be reused on all copies, yet appear fresh in
every group. The proof uses the homogeneous polynomial product
inequality~\cite{bombieri}.

Our comparison allows a persistent quantum register. We use the
measure-and-prepare technique of wire cutting~\cite{wire} at one
boundary per comparison. For a different persistent-memory lower
bound on signed perturbations of the maximally mixed state see
Tao and Shen~\cite[Theorem 2.2]{memory}. We do not derive a sharp
tradeoff at fixed physical dimension. We give a finite-matrix
criterion when dimensions are unrestricted. Its upper bound needs
only fixed-dimensional adaptive tomography, a setting covered by
stronger dimension-dependent work~\cite{adaptive}.

\section{Optimal sorted chi-squared, KL and Hellinger estimation}\label{sec:1}

\begin{statementblock}{Theorem}{spectrum}{Learning the spectrum}

Write \(\ell=\log d\) and

\[ n_*(d,\varepsilon)=d^2\min\{(\varepsilon\ell)^{-4},
                                   (\varepsilon\ell)^{-2}\}.\]

For sufficiently large \(d\) and \(0<\varepsilon<c\) a single weak Schur sample on \(O(n_*)\) copies of any \(d\)-dimensional state suffices to produce a decreasing positive probability vector \(v\) with

\[ \chi^2(p\|v)=\sum_i (p_i-v_i)^2/v_i\le\varepsilon^2\]

with probability at least \(0.99\), for the sorted spectrum \(p\). Consequently the same complexity suffices for forward relative entropy or squared Hellinger error \(\varepsilon^2\). It is necessary up to constants for each by the standard comparisons to total variation and \href{https://arxiv.org/html/2608.02600v4}{Wang v4, Theorem 5.15}. This imports that lower bound, including its parameter range.

More precisely the method before the positivity adjustment achieves, for any fixed \(a\ge1\), with constants allowed to depend on \(a\),

\[  \left(\sum_i|\sqrt{p_i}-\sqrt{v_i}|^a\right)^{1/a}
       \le C_a d^{1/a-1/2}\varepsilon.\]

All measurements can instead be fixed in advance and made separately on the copies at cost \(O(d^3/(\varepsilon\ell)^4)\) for the strong losses or \(O(d n_*)\) for total variation \(\varepsilon\). No matching single-copy lower bound is asserted.

\end{statementblock}

\href{https://arxiv.org/pdf/1612.00034}{O\textquotesingle Donnell and Wright, Theorems 1.5, 1.7 and 1.16} analyze the empirical diagram, including squared Hellinger loss and the opposite orientation for relative entropy and chi-squared. \href{https://arxiv.org/html/2504.02785v1}{Pelecanos, Tan, Tang and Wright, Theorem 1.1} give an earlier unentangled TV estimator. \href{https://arxiv.org/html/2607.27117v1}{Pelecanos, Spilecki, Tang and Wright, Theorem 1.1 and Section 1.3} improved the empirical Young diagram estimate and proposed a different rate. \href{https://arxiv.org/html/2609.30171v1}{Bakshi, Singh and Tan (BST), Theorems 1.1 and 1.3} already achieved the two displayed TV budgets. Section 3 asks for explicit Schur postprocessing without learning a projector and for nonadaptive single-copy measurements. We use their variance method. The changes are a global oscillatory test with a derivative bound that retains individual eigenvalues, and a localized transport estimate. A TV error \(\varepsilon\) alone allows Hellinger error of order \(\sqrt\varepsilon\) and infinite forward KL.

\subsection{Estimating the characteristic function}\label{estimating-the-characteristic-function}

Put \(T=\sqrt d/\varepsilon\) in the square-root problem and \(T=d/\varepsilon\) for the single-copy linear TV test, which is used \textbf{only for \(\varepsilon\ell\le1\)}. For \(\varepsilon\ell>1\) use the single-copy square-root test also for TV. Its copy count then already equals \(O(d n_*)\), and Cauchy-Schwarz gives TV at most half the square root of forward chi-squared error. Take \(n\) copies at the stated budget with a sufficiently large constant. Fit the symmetric measure of mass \(d\) placing half a unit at each \(\pm\sqrt{p_i}\), or \(\pm p_i\) in the TV variant. For \(0\le t\le T\), estimate \(\operatorname{tr} f_t(\rho)\) with \(f_t(x)=\cos(t\sqrt x)\) or \(\cos(tx)\) respectively. In the estimator use the Maclaurin polynomial \(h\) in \(x\) through degree \(n\). The unbiased power estimates used in this polynomial are as follows.

\begin{itemize}
\tightlist
\item
  Under weak Schur sampling use the character ratio on a \(j\)-cycle for power \(j\ge1\). The constant term has value \(d\). All ratios use the same diagram.
\item
  On independent copies measure the uniform rank-one POVM, returning \(X=(d+1)uu^\dagger-I\). Use the average trace of products of \(j\) distinct matrices over all ordered choices.
\end{itemize}

These are BST Sections 7.1-7.2 with the identity projector. Below, \(\widehat F(t)\) denotes this estimated transform. We show

\[ \mathbb E|\widehat F(t)-\operatorname{tr} f_t(\rho)|^2
       \le d^{1/4}(t/T)^2 .                                      \tag{1}\]

Here and below harmless constant factors can be absorbed for large \(d\).

For a derivative of order \(j\) let \(C_j\) average the permutation operators of all \(j\)-cycles on \(j\) places. The trace derivative tensor is \(W_j C_j\) with \(W_j\) diagonal indexed by \(i_1,\ldots,i_j\). Its entry is the expectation of \(h^{(j)}(\sum U_l p_{i_l})\) for \(U\) uniform on the simplex. This is BST Lemma 7.7 and its divided-difference proof, or follows by expanding each monomial and integrating the multinomial with the simplex factorial moments. BST Lemma 7.3 bounds the variance by

\[ \sum_{j=1}^n \frac{\|W_j C_j (\sqrt M)^{\otimes j}\|_{\rm HS}^2}
 {j!\,n^{\underline j}},
 \quad M=\rho\quad\text{or}\quad 3I\]

in the Schur or single-copy case, in an eigenbasis of \(\rho\). For any positive \(B\),

\[ \|C_j(\sqrt B)^{\otimes j}\|_{\rm HS}^2
 \le \frac{\prod_{l=0}^{j-1}(\operatorname{tr} B+l\|B\|)}{(j-1)!}.
                                                               \tag{2}\]

Indeed for each first cycle the relative permutations of the other cycles are distinct. Extend the positive trace sum to all permutations and use \(\operatorname{tr} B^m\le\operatorname{tr}B\,\|B\|^{m-1}\) on each cycle, as in BST Lemma 7.9.

For the square-root test,

\[ |h^{(j)}(x)|\le (C t)^j(x+j^2/t^2)^{-j/2},\quad 0\le x\le1.   \tag{3}\]

For the entire function use Cauchy\textquotesingle s estimate with radius \(j^2/t^2\) or \(j\sqrt x/t\) according as \(x\) is below or above \(j^2/t^2\). On the circles the imaginary part of the square root is at most \(Cj/t\) by \(|\Im\sqrt z|\le\sqrt{|z-x|}\) and \(|\Im\sqrt z|\le |z-x|/\sqrt x\) using the principal root. The discarded differentiated series has absolute sum at most \(\sum_{m>n}m^j(et/(2m))^{2m}\). Since \(n/T\to\infty\), this is bounded by \((Ct^2/j)^j\) and by \((Ct)^j\): factor out \(t^{2j}\) or \(t^j\) and use \(m>n\ge j\) and \(t/m=o(1)\) in the remaining powers. For the linear test the same argument with ordinary exponential coefficients gives \((Ct)^j\). The discarded undifferentiated series costs at most \(e^{-n}(t/T)\) per eigenvalue in either case.

For \(c_j=j^2/t^2\), Cauchy-Schwarz and \(\mathbb E(\sum U_l a_l)^{-j}=\prod a_l^{-1}\) for positive \(a_l\) (by integrating \(\exp(-\sum a_l y_l)\) in radial simplex coordinates) give

\[ |(W_j)_{i_1\ldots i_j}|
 \le (Ct)^j\prod_l(p_{i_l}+c_j)^{-1/2}.\]

In the Schur case we can therefore apply (2) with \(B=\operatorname{diag}(p_i/(p_i+c_j))\), since the tensor power of a common diagonal commutes with \(C_j\). This is the reason for retaining the individual eigenvalues. Now \(\|B\|\le1\) and \(\operatorname{tr}B\le\min(d,t^2/j^2)\). In the single-copy square-root case use the simpler \((Ct^2/j)^j\) in (3). Since \(n^{\underline j}\ge(n/e)^j\), the bounds on the \(j\)th summand are

\[ j\left[\frac{C}{n}
 \begin{cases}
   \min(dt^2/j^2,t^4/j^4)+t^2/j &\text{Schur},\\
   (d+j)t^4/j^4 &\text{single-copy square root},\\
   (d+j)t^2/j^2 &\text{single-copy linear}.
 \end{cases}\right]^j .\]

For clarity, for the Schur bound with \(T^4/n=O(\ell^4)\), \(T^2/n=O(\ell^4/T^2)=o(1)\). With \(dT^2/n=O(\ell^2)\) instead, \(T^2/n=O(\ell^2/d)\). The other cases have the same bounds with \(dT^4/n\) or \(dT^2/n\) respectively. In the latter case the fine-regime budget gives \(dT^2/n=O(\ell^2)\). After extracting \((t/T)^2\), every sum is bounded by sums of \(j(c\ell/j)^{bj}\) for \(b=2,4\) and a vanishing geometric remainder. The number \(c\) can be made arbitrarily small by increasing the sample constant. Splitting at \(2c\ell\) and maximizing \(j\log(c\ell/j)\) below it gives (1).

\subsection{Locating the atoms with the same observations}\label{locating-the-atoms-with-the-same-observations}

We need preliminary locations with error at most \(A=C\ell^2/T\) in the selected coordinates simultaneously. These only constrain a fit. Independence from the transform estimate is unnecessary.

For single-copy measurements use the sorted eigenvalues of the mean of the \(X\) matrices clipped into \([0,1]\). Its operator error is \(O(\sqrt{d/n})\) with high probability. For a fixed unit vector \(v\), \(d|\langle u,v\rangle|^2\) has an exponential tail under Haar by the beta integral and still does under density \(d\langle u,\rho u\rangle\) by Cauchy-Schwarz and its second moment at most two. Apply scalar Bernstein and a \(1/4\)-net of size \(9^{2d}\). Weyl\textquotesingle s inequality then suffices in linear coordinates, and the elementary square-root inequality suffices in root coordinates.

Here is explicit classical randomization of a Schur diagram achieving the root bound. Draw \(m\) Poisson with mean \(\nu=n/2\). Declare failure if \(m>n\). Delete boxes down to size \(m\), with probabilities \(f^\mu/f^\lambda\) for a predecessor \(\mu\) of \(\lambda\), where \(f^\lambda\) counts standard tableaux. By branching and the one-box Pieri rule the remaining shape has law \(f^\lambda s_\lambda(p)\) at size \(m\), with \(s_\lambda\) the Schur polynomial. Given this remaining shape \(\lambda\), sample a complex \(d\) by \(d\) matrix \(Z\) with density relative to independent standard complex Gaussians

\[ \frac{f^\lambda s_\lambda(Z^\dagger Z)}
      {m!\,s_\lambda(1^d)^2}.\]

This is an explicit probability kernel. For example one may tilt the squared Gaussian radius from shape \(d^2\) to \(d^2+m\) and rejection sample the direction on the unit sphere using the bounded homogeneous polynomial tilt there. On that sphere \(s_\lambda(Z^\dagger Z)\le
s_\lambda(1^d)\) by nonnegative coefficients. This need not be efficient.

Indeed the resulting Poisson mixture, including the theoretical draws above \(n\), is distributed as

\[ Z=G+\sqrt{\nu}\,U\operatorname{diag}(\sqrt p)V^\dagger\]

with independent Haar \(U,V\) and standard complex Gaussian \(G\). To see this expand the shifted Gaussian density relative to the central one. Phase averaging leaves matching powers of the trace and conjugate trace, with coefficients \(e^{-\nu}\nu^m/(m!)^2\). Expand each trace power by \((\operatorname{tr}X)^m=\sum f^\lambda s_\lambda(X)\). Schur orthogonality for \(U\) and \(V\) gives \(\sum_{\lambda\vdash m}(f^\lambda)^2 s_\lambda(Z^\dagger Z)
s_\lambda(p)/s_\lambda(1^d)^2\). This also proves normalization of each kernel by integrating and comparing the homogeneous Schur coefficients (extend off the simplex by homogeneity). The Gaussian operator norm is \(O(\sqrt d)\) by two sphere nets and scalar Gaussian tails. Thus the singular values of \(Z/\sqrt\nu\) have the required simultaneous accuracy, with arbitrarily high fixed success probability.

\subsection{Transport after smoothing}\label{transport-after-smoothing}

Among sorted probability vectors whose chosen coordinates are within \(A\) of the preliminary locations, minimize

\[  \int_0^T |\widehat F(t)-F_v(t)|^2\,\frac{dt}{t^2},\]

where \(F_v\) is the sum of the exact cosines. Use an arbitrary answer on an empty set. This is a compact continuous optimization, and additive slack \(1/T\) suffices. For a finite search one may use a sufficiently fine rational grid on the probability simplex, enlarging the location tolerance by \(1/(dT)\) and taking coordinate errors below \(1/(dT)\). The transform then changes by at most \(t/T\) and the squared norm cost of this change is at most \(1/T\).

On the location event the true spectrum is feasible. By (1), Markov and the triangle inequality, with high constant probability

\[  \int_0^T|F_v-F_p|^2\,dt/t^2 \le C d^{1/4}/T.\]

Take a nonnegative Schwartz probability density with Fourier transform supported in \([-1,1]\) (square a real band-limited Schwartz function with half that bandwidth and normalize). Convolve each symmetric mass-\(d\) measure with this density scaled to width \(1/T\). By Plancherel the squared \(L^2\) norm of their cumulative difference is at most \(C d^{1/4}/T\). The division by frequency is legitimate since the total masses agree.

The original atoms have a matching with displacement at most \(2A\), absorbing grid slack. The smoothed measures also have such a matching by using common noise. Hence the increasing transport of the smoothed measures moves every quantile by at most \(2A\). On the union of the radius-\(4A\) intervals around the original atoms, integrating the absolute cumulative difference costs at most \(C\sqrt{dA\,d^{1/4}/T}\) by Cauchy-Schwarz. Outside, the common-noise coupling costs at most \(2dA\Pr(|Z_0|>AT)\) where \(Z_0\) has the fixed Schwartz density. Indeed only segments with noise that large can cross these points. The integral over the entire line is the unnormalized one-dimensional transport cost of order one. Multiplying by \((2A)^{a-1}\) thus bounds the order-\(a\) cost of the increasing coupling by \(O_a(d/T^a)\), since a fixed power of \(\log d\) is dominated by \(d^{3/8}\) and the noise tail beats any power of \(AT\). Undoing both smoothings costs the same order by the triangle inequality. Sorting the signed atoms gives the claimed positive-coordinate guarantee.

Finally in root coordinates use \(a=4\), which implies the order-two bound. Put \(w_i=v_i+T^{-2}\) and return \(w/(1+d/T^2)\). The inequality

\[ (p_i-w_i)^2/w_i
 \le C\left(T^{-2}+|\sqrt{p_i}-\sqrt{v_i}|^2+
             T^2|\sqrt{p_i}-\sqrt{v_i}|^4\right)\]

follows by expanding the difference of squares. Since \(\sum p_i^2/w_i=\sum(p_i-w_i)^2/w_i+1-d/T^2\), normalization preserves the \(O(\varepsilon^2)\) bound. Adjust the accuracy by a constant factor and choose the preceding fixed failure probabilities to sum to at most \(0.01\). This completes the proof.

\subsection{All fixed forward Renyi orders above one}\label{all-fixed-forward-renyi-orders-above-one}

Use the same fit with \(a=\max(4,2\alpha)\) for any fixed order \(\alpha>1\) and a sample constant depending on it. For \(z\ge0\),

\[ z^\alpha-1-\alpha(z-1)
 \le C_\alpha\big((\sqrt z-1)^2+|\sqrt z-1|^a\big).\]

Taylor expansion at one and comparison at infinity suffice. First use the unnormalized \(w\) above. Its square roots differ from those of the fit by at most \(1/T\). Multiply the inequality by \(w_i\) at \(z=p_i/w_i\) and sum. The first term costs \(O_\alpha(d/T^2)\) and the second at most \(C_\alpha T^{a-2}d/T^a\) since \(w_i\ge T^{-2}\). Normalizing multiplies \(\sum p_i^\alpha w_i^{1-\alpha}\) by \((1+\varepsilon^2)^{\alpha-1}\). Taking its logarithm and dividing by \(\alpha-1\) proves the same rate. The lower bound follows by monotonicity from KL. This does not give a bound uniform in the order.

\subsection{Failure checks}\label{failure-checks}

A TV bound applied directly cannot control unseen small eigenvalues. An unweighted maximum of the derivatives at zero would lose the fine accuracy regime. Integrating a uniform Fourier error over the entire axis without the coarse locations can cost a factor depending on \(\varepsilon^{-1}\). The construction above pays for the locations with the same observations and uses the actual union of translated intervals. The chi-squared direction matters at a zero eigenvalue. No reverse KL bound is possible for the strictly positive answer.

\section{Optimal tolerant rank testing in arbitrary dimension}\label{sec:2}

\begin{statementblock}{Theorem}{testing}{Tolerant rank testing}

Fix \(0<\eta\le1\). For all sufficiently large \(r\) and \(0<\varepsilon\le\varepsilon_0\) one weak Schur sample on

\[ O_\eta\left(\frac{r^2}{\varepsilon\log^2 r\,
                    \max\{1,\varepsilon\log^2 r\}}\right)
 =O_\eta(n_*(r,\sqrt\varepsilon))\]

copies distinguishes distance at most \((1-\eta)\varepsilon\) from distance at least \(\varepsilon\) to rank at most \(r\), with probability at least \(0.99\). Distance means half trace norm. There is no bound on the finite ambient dimension. The rate is sharp in the worst case over dimensions even for an exactly low-rank null by \href{https://arxiv.org/html/2608.02600v4}{Wang, Theorem 5.22}. For bipartite pure states and distance to pure states of Schmidt rank at most \(r\), replace \(\varepsilon\) in the cost by \(\varepsilon^2\). This too is sharp by Wang, Theorem 5.23. These are copy bounds with unrestricted processing.

\end{statementblock}

\href{https://arxiv.org/pdf/1501.05028}{O\textquotesingle Donnell and Wright, Theorem 1.11 and Proposition 6.1} study rank testing with a one-sided guarantee. Their order \(r^2/\varepsilon\) for perfect completeness is consistent with the smaller cost here. Our test may err even on exactly low-rank states.

\subsection{Why cap the eigenvalues?}\label{why-cap-the-eigenvalues}

Let \(\tau=\sum_{i>r}p_i\), padding with zeros. Measuring outside a candidate support gives distance at least \(\tau\) by the variational principle. Renormalizing the top \(r\) entries attains it. For Schmidt rank, projection onto the best local support retains squared overlap \(1-\tau\), giving distance \(\sqrt\tau\). Measuring the reduction therefore suffices, with a fixed relative gap also after squaring.

For any \(y>0\) we have

\[ y\left(\sum_i\min(p_i/y,1)-r\right)\le\tau .\]

Equality holds at \(y=p_{r+1}>0\). Thus a cap just below \(p_{r+1}\) counts the first \(r\) eigenvalues in full and nearly weighs the rest by their mass. Even a small fixed loss on each of the first \(r\) can ruin this argument. We make that loss small only where needed.

\subsection{A cap with two different accuracies}\label{a-cap-with-two-different-accuracies}

Put \(h=\eta/16\). For \(0<\lambda\le h\) we construct a function \(F\) with

\[ (1-\lambda)\min(u,1)\le F(u)\le\min\{u/(1-h),1\},\quad u\ge0 .\]

As a function of \(x=\sqrt u\) it is a cosine transform of a real signed measure of variation \(O_h(\sqrt m)\) supported on \(|t|\le O_h(m)\), where \(m=O_h(1+\log(1/\lambda))\).

Indeed take \(b(u)=1-\operatorname{sinc}^2(A\sqrt u)\), where \(\operatorname{sinc}(z)=\sin(z)/z\) with value one at zero. For sufficiently small fixed \(A>0\), writing \(s=A^2/3\),

\[ (1-h/2)s\min(u,1)\le b(u)\le su .\]

The upper bound follows by writing the squared sinc as the characteristic function of a sum of two independent uniforms on \([-A,A]\) at \(\sqrt u\) and using \(1-\cos v\le v^2/2\). For the lower bound use Taylor expansion up to a fixed small argument. Beyond it the squared sinc is bounded strictly below one, so reducing \(A\) suffices.

Let \(G(b)\) be the expectation of \(\min\{J/[m(1-h)s],1\}\) for \(J\) binomial with parameters \(m,b\). This polynomial is increasing and concave since the first and second differences of its coefficients in the Bernstein basis have those signs, as seen by differentiating the basis. At \(b=(1-h/2)s\) a binomial tail bound gives \(G(b)\ge1-\lambda\) for the stated choice of \(m\). Concavity from \(G(0)=0\) gives the lower bound for \(F=G\circ b\), and the mean gives the upper bound.

Expanding the polynomial proves the support bound by convolution. To control variation, avoid summing absolute coefficients. Concavity gives \(G(b)\ge b\), so \(0\le1-F(x^2)\le\operatorname{sinc}^2(Ax)\). Its \(L^2\) norm is bounded independently of \(m\). Plancherel and Cauchy-Schwarz on the support give the stated variation after restoring the unit atom at zero.

\subsection{One diagram tests every cap}\label{one-diagram-tests-every-cap}

Use \(\delta=\varepsilon(1+h)^k\le1\), \(k\ge0\), and \(q=(1+h)^j\), \(j\ge0\), up to and including the first \(Q\ge4r/h\). For each pair take

\[ y=\delta/q,\quad \lambda=h\min(1,q/r),\quad S=\sum_i F(p_i/y).\]

Reject if any estimate of \(S\) exceeds \(r+(1-\eta/2)q\).

Under the null \(S\le r+\tau/[(1-h)y]\le r+(1-\eta)/(1-h)\cdot q\). Under the alternative choose \(\delta\le\tau<(1+h)\delta\) and write \(a=p_{r+1}\). If \(a<\delta/Q\), use \(q=Q\). The tail alone contributes at least \((1-h)Q\). Otherwise choose the first \(q\ge\delta/a\), starting at one. Then \(y\le a\le(1+h)y\). The first \(r\) terms lose at most \(\lambda r\le hq\) and the tail contributes at least \((1-h)q/(1+h)\). In both cases errors at most \(hq\) suffice. Only one scale needs to work under the alternative.

\subsection{Paying for all the scales}\label{paying-for-all-the-scales}

For \(\tau\le(1+h)\delta\), use \(T_0=C_h\sqrt{r/\delta}\). The frequencies needed for this cap satisfy \(|t|\le C'_h m\sqrt{q/\delta}\le T_0\) since \(m=O_h(1+\log(Q/q))\). The proof of (1) for weak Schur sampling works with \(r\) in place of dimension. Indeed

\[ \operatorname{tr} B\le\min(t^2/j^2,r+\tau t^2/j^2)
                     \le\min(t^2/j^2,C''_h r).\]

For the discarded series sum over eigenvalues first and use \(\sum_i p_i^k\le1\) for every \(k\ge1\). Thus there is no dimension multiplier in the bias. The constant term cancels exactly because \(F(0)=0\).

Take \(n\) a large enough constant times \(n_*(r,\sqrt\varepsilon)\). At the smaller budget proportional to \(n_*(r,\sqrt\delta)\) the summation giving (1) bounds the variance by \(r^{1/4}(t/T_0)^2\) up to constants. At the actual budget each summand gains at least a factor \(\varepsilon/\delta\) in the upper bound, since it contains \(n^{-j}\) and the derivative estimates are uniform for all larger truncation degrees. The exponentially small bias fits the same bound since \(n\gg T_0\) and \(n\ge\delta/\varepsilon\) for large \(r\).

Integrate the polynomial transform estimates against the rescaled signed measure. The triangle inequality in mean square gives

\[ \mathbb E|\widehat S-S|^2
 \le C_h m^3 r^{1/4}\frac{q}{r}\frac{\varepsilon}{\delta}.\]

Dividing by \((hq)^2\) and summing over the geometric grids costs \(O_h(r^{-3/4}(1+\log r)^3)=o(1)\). Chebyshev\textquotesingle s inequality applies at all pairs under the null and at the chosen pair under the alternative. No unions over ambient eigenvalues or independent measurements at successive scales are needed.

\subsection{The whole tail curve without a union bound over ranks}\label{the-whole-tail-curve-without-a-union-bound-over-ranks}

\begin{statementblock}{Theorem}{curve}{All approximation errors at once}

Fix \(0<\eta<1\). From one diagram of size \(n\) we can produce a decreasing probability vector whose tails \(\widehat\tau_k\) estimate every \(\tau_k=\sum_{i>k}p_i\), \(k\ge1\), with simultaneous probability at least \(0.99\) and

\[ |\widehat\tau_k-\tau_k|\le
 \eta\tau_k+C_\eta\frac{\min\{k^2/n,k/\sqrt n\}}{\log^2(2k)}.\]

This estimates the entire sequence of best rank approximation errors. The additive term has the necessary order near zero, up to constants depending on \(\eta\), whenever it is sufficiently small and \(k\) sufficiently large. There is no assertion of optimal additive error for a large tail.

\end{statementblock}

Compare the truncated total variation estimate of \href{https://arxiv.org/pdf/1508.01907\#page=3}{O\textquotesingle Donnell and Wright, Theorem 1.7 and Corollary 1.8}.

Use the preceding proof with gap \(\alpha=\eta/16\) in place of \(\eta\), so \(h=\alpha/16\). Take dyadic \(r\) starting at a sufficiently large constant. Assign each \(k\) to the first such \(r\ge k\). Start the \(\delta\) grid at

\[ u_r=D_\eta\min\{r^2/n,r/\sqrt n\}/\log^2(2r).\]

This inverts the required sample size up to constants. If \(u_r>1\), return a preliminary answer of zero for that group. Otherwise retain the same \(q\) grid and caps for the whole group. At each pair of grid points with \(\tau_r\le(1+h)\delta\), require error at most \(hq\). The sum of failure probabilities over dyadic \(r\) is less than \(0.01\) by the last bound, taking the starting rank large enough. There is no need to know which pairs satisfy this condition.

For each assigned \(k\), take as preliminary answer \(z_k\) the largest \(\delta\) with some estimate above \(k+(1-\alpha/2)q\), or zero if none. No \(\delta\) with \(\tau_k\le(1-\alpha)\delta\) can pass, since \(\tau_r\le\tau_k\) and the null calculation only subtracts \(k\). If \(\tau_k\ge u_r\), the grid point immediately at or below it passes by the alternative calculation with \(a=p_{k+1}\), since \(\lambda k\le hq\) and \(Q\ge4k/h\). Thus \(z_k\) lies between \(\tau_k/(1+h)\) and \(\tau_k/(1-\alpha)\) above the floor, with the upper bound still valid below it.

Choose any decreasing probability vector of the input dimension with tails \(w_k\) satisfying \(|z_k-w_k|\le 2\alpha w_k+u_r\) for all relevant \(k\). These are linear inequalities. Use any default on failure. On the good event the true spectrum is feasible, so \((1-2\alpha)|w_k-\tau_k|\le4\alpha\tau_k+2u_r\). Rounding \(k\) up costs only a factor depending on \(\eta\). For necessity, any uniform additive error \(b\) would test separation \(3b/(1-\eta)\) by thresholding at \(3b/2\). Inverting Wang\textquotesingle s rank bound gives the stated order.

\section{Testing pure states on trees}\label{sec:3}

\begin{statementblock}{Theorem}{tree}{Two-sided tree testing}

Fix \(A>0\). For any tree with \(m\) edges, \(1\le m\le r^A\), a pure state belongs to the bond-\(r\) class if its Schmidt rank across every edge cut is at most \(r\). To distinguish membership from trace distance at least \(\varepsilon\) to this class with success \(2/3\), the worst-case copy complexity over local dimensions is

\[ \Theta_A\left(\frac{m r^2}{\varepsilon^2\log^2 r\,
                   \max\{1,\varepsilon^2\log^2 r/m\}}\right).\]

Here \(r\) is sufficiently large and \(0<\varepsilon\le\varepsilon_0\) for a small absolute constant. This includes matrix product states by taking a path. The lower examples allow the dimension of a site to grow exponentially in its degree.

\end{statementblock}

\subsection{One batch measures all cuts}\label{one-batch-measures-all-cuts}

Root the tree and measure the Schur diagrams on the descendant sides. These projectors commute. Each is a central element in the group algebra of copy permutations on its side. A permutation on a larger side factors into the same permutation on the smaller side and one on the difference. Disjoint sides commute directly. Thus every marginal is the required weak Schur sample.

By \href{https://arxiv.org/html/2410.21417}{Lovitz and Lowe, Corollary 3.3} a far state has some edge with omitted mass at least \(\varepsilon^2/(2m)\). Apply the rank test with this separation and exact null. A single batch has failure \(O(r^{-3/4}\log^3 r)\) on every null edge and on any specified far edge under the alternative. Take a sufficiently large odd constant depending on \(A\) of independent batches, vote separately at each edge and reject if any vote rejects. Indeed a majority error with \(2j+1\) batches costs at most \(2^{2j+1}\) times the single error to power \(j+1\). This pays for the union over all edges.

\subsection{Why the cost multiplies by the number of edges}\label{why-the-cost-multiplies-by-the-number-of-edges}

We adapt \href{https://arxiv.org/html/2608.02600v4}{Wang, Theorems 5.22 and 5.24}. Two changes matter. Use the general moment range in (20) even for a single edge, and join the hard pairs at vertices instead of using only disjoint pairs. Set \(z=1-(1-\varepsilon^2)^{1/m}\), of order \(\varepsilon^2/m\). We need two distributions on reduced states, one supported at rank at most \(r\), one supported on tails at least \(z\), whose averaged copy states have trace distance \(o(1/m)\).

Here are the quantitative details because constant error in the rank lower bound would not suffice. Use Wang\textquotesingle s Lemma 5.20 and the proof of Theorem 5.22 with

\[ K=\lceil C_A\log r\rceil,\quad
 t=\max\{1/(100K^2),2z/c\},\quad p=z/(ct),\]

where \(c\) is the small constant in his rank transfer, Lemma 5.21. In his notation choose \(q\) nearest to \((r-1)/(3+\pi_*)\), with \(\pi_*\) the average of the two nonzero probabilities, and \(D=4q\). By (43) the rank cutoff is admissible. Scaling the matched pair by \(t\) gives \(M=\max(1,100tK^2-1)\), with \((1+M)^2\log D=o(D)\). For \(n_0=\lfloor c'D^2/M^2\rfloor\) with small \(c'\), (20) bounds the trace distance before padding for up to \(n_0\) copies by

\[ q\left(4^{-K}+\exp[-D/(384M^2)]\right).\]

Condition each prior on its event in the proof of Lemma 5.21. The \(q\) variables are independent, bounded by \(1+M\), with mean at most one and nonzero probability gap at least \(1/4\). The event requires sum at most \(D/2\) and the correct one-sided count within the margin of one eighth of that probability gap times \(q\). By Hoeffding the conditioning adds at most \(O(\exp[-\Omega(D/(1+M)^2)])\) to the distance. Padding by a common orthogonal atom of weight \(1-p\) gives the two required promises by that lemma. On at most \(n_0/(8p)\) copies the binomial tail in (42) adds at most \((e/8)^{n_0}\). The total is \(o(1/m)\) for large enough \(C_A\). Substitution gives \(n_0/p\) of the asserted order in both regimes.

Purify each edge independently with Haar randomness on its auxiliary system. On any given number of copies this is a common quantum channel on copies of the reduction by \href{https://arxiv.org/html/2607.27117v1}{Pelecanos et al., Lemma 3.2}, so the distance cannot increase. To see that a single channel works across ranks, take the dimension parameter in that lemma to be \(D+1\). Its full-rank identity extends to deficient ranks by continuity of the canonical square-root purification and Haar average. Tensor these pairs and group incident registers at each vertex. The two averaged experiments differ by \(o(1)\) by telescoping over edges.

In the low-rank case every edge satisfies the promise. In the other case a unit vector from the bond-\(r\) class has squared overlap at most \((1-z)^m\) with the product. Indeed contract that vector against a target pair at a leaf. Its leaf support has dimension at most \(r\), so projecting the pair onto the support gives norm at most \(\sqrt{1-z}\). The norm after contraction is at most \(\sqrt{1-z}\) times the old one. Each remaining cut has both contracted registers on one side, so its Schmidt rank cannot increase. Remove leaves successively. This is the leaf argument of Lovitz and Lowe, Lemma 4.1, allowing different pairs. The resulting trace distance to the class is at least \(\varepsilon\). The two prior experiments are consequently on opposite sides of the promise, proving the lower bound.

\section{The price of never rejecting a member}\label{sec:4}

\begin{statementblock}{Theorem}{perfect}{The one-sided cost}

Let a tree have \(m\ge1\) edges with arbitrary positive integer rank bounds \(r_i\). A member has Schmidt rank at most \(r_i\) across edge \(i\). At trace distance at least \(\varepsilon\) from membership, \(0<\varepsilon\le1/4\), the copy order for rejection probability at least \(2/3\) and perfect acceptance on all members is

\[ \Theta(D/\varepsilon^2),\qquad
 D=\max\left\{\sum_i r_i^2 x_i:\ x_i\ge0,\quad
                                      \sum_i x_i^{r_i}\le1\right\}.
                                                                    \tag{4}\]

The constants are absolute. The upper bound holds in arbitrary local dimensions. The lower bound allows the dimension to grow with degree. At common rank \(r\) Jensen gives \(D=r^2m^{1-1/r}\).

\end{statementblock}

\href{https://arxiv.org/html/2410.21417}{Lovitz and Lowe, Theorem 1.1 and Section 1.3} give the upper bound \(O(mr^2/\varepsilon^2)\) and ask what happens at constant bond dimension. For rank two the power of \(m\) is \(1/2\). At rank three it is already \(2/3\). One cannot see this distinction by looking only for a cut whose individual tail exceeds \(\varepsilon^2/m\).

Our test on \(N\) copies projects onto the span of all \(N\)th powers of members, accepting on this span. To bound rejection on a particular input \(\psi\), we can use \textbf{any} vector orthogonal to that span. The vector can depend on \(\psi\). We construct one by combining antisymmetric tensors for individual cuts. Their correlations would be expensive even on a path. A randomized truncation lets us represent their sum by vectors on mutually orthogonal discarded subspaces. No part of this truncation has to be implemented.

\subsection{Randomly discarding a little more than the tail}\label{randomly-discarding-a-little-more-than-the-tail}

Root the tree and process descendants before parents. Write \(P\) for the current projector on one copy, initially the identity. At step \(i\) split into the descendant subtree and its complement. All earlier subtree supports are contained in one of these two sides. Thus \(P\) is a product across this cut. Take the unnormalized Schmidt decomposition

\[          \chi=P\psi=\sum_j \sqrt{\lambda_j}\, a_j\otimes b_j\]

in decreasing order of the positive weights. Write \(r=r_i\), \(d=r+1\), \(\tau=\sum_{j>r}\lambda_j\). Discard the whole tail and independently discard each available direction \(j\le r\) with probability

\[                      \min(1,\tau/(d\lambda_j)).\]

Let \(P'\) project onto the remaining descendant directions within the old range, retaining the old complementary support. In particular \(P'\le P\) since the positive Schmidt directions already lie in their respective old supports. Replace \(P\) by \(P'\).

Stop at the end or when \(\|P'\psi\|^2<1/2\). The total squared loss on every path is at least \(\varepsilon^2\) on a far input. Indeed early stopping loses at least half. Otherwise the normalized final projection belongs to the tree class, since all chosen supports persist. At each step the conditional expected loss is at most \(2\tau\). We therefore have \(\mathbb E\sum_i\tau_i\ge\varepsilon^2/2\), with the sum over visited edges. This argument uses unnormalized weights so the losses add exactly.

Write \(u_i=r_i^2/D\le1\). In forming the witness use only steps of positive tail and, if \(r_i>1\), only those with

\[                \tau_i\ge (\varepsilon^2/4)u_i^{r_i/(r_i-1)}.\]

The retained expected sum \(S=\mathbb E\sum_{\rm used}\tau_i\) is at least \(\varepsilon^2/4\). In fact \(H=\sum_{r_i>1}u_i^{r_i/(r_i-1)}\le1\). If \(H>1\), take \(x_i=u_i^{1/(r_i-1)}/\sqrt H\) on those indices and zero elsewhere. This is feasible in (4) with value \(D\sqrt H\), a contradiction.

\subsection{Which correlations have to be paid for?}\label{which-correlations-have-to-be-paid-for}

Fix one used step, before its random discards. Let \(A_d\) project the \(d\) descendant registers onto their antisymmetric subspace. Define

\[       w=\frac{A_d\chi^{\otimes d}}{e_d},\qquad
       e_j=\sum_{|I|=j}\lambda_I,\qquad
       \lambda_I=\prod_{h\in I}\lambda_h .\]

Then \(w\) is orthogonal to every \(d\)th power of a member, because a member\textquotesingle s descendant support has dimension at most \(d-1\). It is symmetric under joint permutations of the copies. In the Schmidt bases write \([I]\) for the tensor product of the two normalized wedges on \(I\), both ordered by increasing index. Expanding the antisymmetrizer gives \(A_d\chi^{\otimes d}=\sum_{|I|=d}\sqrt{\lambda_I}[I]\). Hence \(\langle\psi^{\otimes d},w\rangle=1\), since \(P^{\otimes d}\) fixes \(w\).

For \(1\le l\le d\) contract \(d-l\) slots against \(\psi\) to form \(w_l\). Equivalently contract against \(\chi\). Draw a \(d\)-set \(J\) with probabilities \(\lambda_J/e_d\) and put \(\pi_I=\Pr(I\subseteq J)\). Then

\[          w_l=\binom dl^{-1}\sum_{|I|=l}
                         \frac{\pi_I}{\sqrt{\lambda_I}}[I].         \tag{5}\]

Indeed the contracted indices must agree on the two sides. For each \(I\subseteq J\) the signs cancel and the wedge normalization gives \(l!(d-l)!/d!\). In particular \(\sum_{|I|=l}\pi_I=\binom dl\).

Let \(p_I\) be the conditional probability that the current step discards at least one direction indexed by \(I\). Multiply each term of (5) by the indicator of this event divided by \(p_I\), obtaining \(Z_l\). Its conditional mean is \(w_l\). More importantly,

\[          Z_l\in\operatorname{ran}(P^{\otimes l}-(P')^{\otimes l}).\]

A wedge containing a discarded direction is orthogonal to the remaining tensor power. Thus for fixed \(l\) the realized vectors from different steps are mutually orthogonal along every path.

Write \(d^{\underline l}=d!/(d-l)!\). Since \(j e_j\ge\tau e_{j-1}\) for \(1\le j\le d\) by counting extensions of a \((j-1)\)-set,

\[       \frac{\pi_I}{\lambda_I}\le \frac{e_{d-l}}{e_d}
                         \le d^{\underline l}\tau^{-l}.\]

If \(p_I<1\), all indices are in the head, all weights exceed \(\tau/d\) and \(p_I\ge\tau/(d\min_{h\in I}\lambda_h)\). Hence \(1/(\lambda_I p_I)\le(d/\tau)^l\). By orthogonality of distinct wedges, conditionally at this step,

\[ \mathbb E\|Z_l\|^2=
       \binom dl^{-2}\sum_{|I|=l}\frac{\pi_I^2}{\lambda_I p_I}
       \le \frac{(d/\tau)^l}{\binom dl}
       \le e^l l!\,\tau^{-l}.                                    \tag{6}\]

The last bound uses the geometric mean of the largest \(l\) factors of \(d!\), at least \((d!)^{1/d}\ge d/e\). At \(l=d\) every set meets the tail. Here we save one power,

\[          \mathbb E\|Z_d\|^2=1/e_d\le 2d!\,\tau^{1-d},             \tag{7}\]

by starting the extension bound at \(e_1=\|\chi\|^2\ge1/2\).

\subsection{One projection detects the combined witness}\label{one-projection-detects-the-combined-witness}

For \(N\ge\max_i d_i\) with \(d_i=r_i+1\), put \(w\) on a uniformly chosen \(d_i\)-subset of the \(N\) slots and pad the others with \(\psi\). Average the resulting vectors, multiply by \(\tau_i\), sum over used steps and take expectation over truncations. Call this vector \(W\). It is orthogonal to all member powers, with overlap \(S\) against \(\psi^{\otimes N}\). We bound its component perpendicular to this input.

Decompose each slot as the line of \(\psi\) and its orthogonal complement with projector \(Q\). For a fixed set of \(l>0\) slots in the complement, the other slots contract against \(\psi\). The set must lie in the selected \(d_i\)-subset, of probability \(\binom{d_i}l/\binom Nl\). Thus

\[ \|W\|^2-S^2 =
 \sum_{l\ge1}\frac1{\binom Nl}
 \left\|Q^{\otimes l}\mathbb E\sum_{i:\,d_i\ge l}
              \tau_i\binom{d_i}l Z_{i,l}\right\|^2,                \tag{8}\]

summing only over used steps. The conditional mean substitution is valid since use and weight are decided before this step\textquotesingle s discards. Drop the projection \textbf{on the sum}, then use Jensen and pathwise orthogonality. Projecting the individual discarded spaces first could spoil orthogonality.

By (6), (7) and \(\binom dl^2/\binom Nl\le (d^2/N)^l/l!\), the result is at most

\[ \mathbb E\sum_i \tau_i\left[
  \sum_{l=1}^{r_i}(C r_i^2/N)^l\tau_i^{1-l}
   +(C r_i^2/N)^{r_i+1}\tau_i^{1-r_i}\right].                     \tag{9}\]

Take \(N\ge K D/\varepsilon^2\) for a large absolute \(K\). At \(r_i>1\) each inner summand is at most

\[  \varepsilon^2(4C/K)^l
           u_i^{(r_i-l)/(r_i-1)}\le\varepsilon^2(4C/K)^l .\]

At rank one the same bound holds directly. The last term of the bracket is at most the preceding term since \(C r_i^2/N\le1\). Thus (9) is at most \(S\varepsilon^2/8\le S^2/2\). The projection rejects with probability at least \(S^2/\|W\|^2\ge2/3\) by Cauchy-Schwarz.

\subsection{The matching product}\label{the-matching-product}

Choose maximizing \(x_i\) and put on edge \(i\) a pure pair with one heavy squared Schmidt coefficient and \(2r_i\) equal light ones of total mass \(a_i=4\varepsilon^2 r_i^2 x_i/D\). Group incident registers at each site. Each tail is at least \(a_i/2\), so the leaf argument bounds the squared overlap with any member by \(\prod_i(1-a_i/2)\le e^{-2\varepsilon^2}\le1-\varepsilon^2\). The leaf proof uses only the bound for the edge being removed.

The accepting span contains the tensor product of the accepting spans for the edges. Indeed products of powers of rank-bounded pairs are powers of members after regrouping. By \href{https://arxiv.org/html/2410.21417}{Lovitz and Lowe, Theorem 2.4, Lemmas 2.7 and 4.2 and (19)}, rejection on this input is at most the sum of the probabilities that an edge diagram has more than \(r_i\) rows. In their random-word description this requires a strictly decreasing subsequence of length \(r_i+1\). At most one letter can be heavy. Any specified \(r_i\) positions are light and strictly decreasing with probability at most \(a_i^{r_i}/r_i!\) by exchangeability. Thus rejection is at most

\[ \sum_i\binom N{r_i} a_i^{r_i}/r_i!
 \le \sum_i(e^2 N a_i/r_i^2)^{r_i}\le 1/3\]

if \(N\le D/(12e^2\varepsilon^2)\), since \(\sum_i x_i^{r_i}\le1\). This proves (4).

The same rate holds for testing products of \(m\) specified pairs of ranks at most \(r_i\) against arbitrary pure alternatives. Join the pairs into a path with rank-one cuts between them. These cuts enforce precisely the product condition and increase \(D\) by at most one. At rank two this gives \(O(\sqrt m/\varepsilon^2)\) even for arbitrary dimensions, improving the upper bound \(O(\sqrt m/\varepsilon^4)\) for qutrit pairs in \href{https://arxiv.org/html/2410.21417}{Lovitz and Lowe, Theorem 5.4}.

\section{What if errors on members are allowed?}\label{sec:5}

\begin{statementblock}{Theorem}{fixed}{Fixed bond dimension}

For each fixed integer \(r\ge1\), both error conventions cost

\[                 \Theta_r(h^{1-1/r}/\varepsilon^2)\]

copies on \textbf{each specified tree with specified finite local dimensions}, whenever the far promise is nonempty and \(0<\varepsilon\le1/4\). Here \(h\) counts the distinct edge bipartitions of the nontrivial sites for which the products of physical dimensions on both sides exceed \(r\). Identify a cut and its reversal. If \(h=0\) every input is a member. In particular a path of qubits has \(h=m-O_r(1)\) for large \(m\). A star of qubits has \(h=0\) for \(r\ge2\).

\end{statementblock}

This addresses both constant-bond questions of \href{https://arxiv.org/html/2410.21417}{Lovitz and Lowe, Section 1.3}. At rank two the square-root guess works. Already at rank three, even allowing error on members costs order \(h^{2/3}\) for fixed small distance. The constants depend on the rank. This argument cannot substitute for a bound uniform in growing rank.

\subsection{Count independent places to hide a defect}\label{count-independent-places-to-hide-a-defect}

Erase trivial leaves and suppress degree-two vertices of physical dimension one. This removes only vacuous or duplicate cuts. Contract every edge with a vacuous rank constraint, multiplying the dimensions at its endpoints. These changes preserve the Hilbert space, all remaining cuts and the class. An internal vertex of dimension one remaining after contraction has degree at least three. Each leaf has dimension greater than \(r\). The reduced tree has \(h\) edges and gives the asserted upper bound.

Set \(k=\lceil\log_2(r+1)\rceil\). We can place \(b\ge c h/k\) pairs of registers of dimension \(r+1\) on the tree. Each has a designated edge separating its two registers. A cut at that edge leaves every other pair intact. Moreover a product of rank-at-most-\(r\) states on those pairs obeys every edge constraint.

To see this let \(L\) be the number of leaves. Pair off leaves by passing an unmatched leaf up from each subtree and matching in pairs at each vertex. The paths have disjoint edges, so any edge separates at most one pair. This gives \(\lfloor L/2\rfloor\) pairs. Alternatively the tree consists of at most \(2L-3\) chains between leaves or branching vertices, with at least \(h+3-2L\) degree-two vertices. Use consecutive disjoint runs of \(2k\) such vertices on each chain. The two halves of each run each accommodate one register, by isometrically embedding in their tensor products. At the middle edge use the pair rank. Inside either half the outside portion of that half uses at most \(k-1\) sites. Choose two levels per site for the embedding, so its dimension is at most \(2^{k-1}\le r\). All unused systems are fixed pure products. This gives at least \((h+3-2L)/(2k)-(2L-3)\) pairs. Taking the better construction proves the count.

For a product with squared Schmidt tails \(\tau_i\) beyond \(r\), its squared overlap with any member is at most \(\prod_i(1-\tau_i)\). Contract one entire pair against the member. The norm left over is the supremum of overlaps against that pair tensored with a unit vector on the rest. Across the designated edge the largest \(r\) squared Schmidt coefficients of such a tensor product sum to at most \(1-\tau_i\), by splitting the pair probabilities. At other designated cuts the contraction acts on one side only, so the remaining ranks do not increase. Iterate. Edge-disjoint paths may share vertices without affecting this argument.

\subsection{Hide the first difference until the rth rare occurrence}\label{hide-the-first-difference-until-the-rth-rare-occurrence}

Suppose \(r\ge2\). Take two lists \(x,y\) of length \(r\) consisting respectively of

\[ \frac{1-\cos(2\pi j/r)}{r},\qquad
 \frac{1-\cos((2j+1)\pi/r)}{r},\quad 0\le j<r .\]

Both sum to one. Only \(x\) has a zero. Their power sums agree through degree \(r-1\), since every nonconstant frequency of absolute value below \(r\) averages to zero on either grid. Write \(\gamma=\min y=(1-\cos(\pi/r))/r\).

Use independent pairs. On each pair use the pure state

\[ \sqrt{1-a}\,|00\rangle+
     \sum_{j=1}^r e^{i\theta_j}\sqrt{a z_{\pi(j)}}\,|jj\rangle ,
 \quad a=2\varepsilon^2/(b\gamma),\]

where \(z=x\) on the null and \(z=y\) on the alternative. Use a uniform permutation and independent uniform phases drawn once per pair, common to all copies. First assume \(a\le1/2\). The null rank is \(r\). Every alternative has squared distance at least \(1-(1-a\gamma)^b\ge1-e^{-2\varepsilon^2}\ge\varepsilon^2\) from the class.

In the mean density matrix of \(N\) copies the phases kill every entry having different letter counts in its two words. Given \(\ell\) nonzero letters, each surviving entry uses a symmetric polynomial of degree \(\ell\) in \(z\) after averaging the permutation. For \(\ell<r\) the two matrices coincide there by the power sums and Newton\textquotesingle s identities. The remaining blocks have common total trace \(\Pr\{\operatorname{Bin}(N,a)\ge r\}\). By telescoping the independent pair factors, the trace distance of the two averaged experiments is therefore at most

\[                b\binom Nr a^r\le b(eNa/r)^r .\]

Success on both promises needs distance at least \(1/3\), giving \(N=\Omega(r\gamma b^{1-1/r}/\varepsilon^2)\). No restriction to Schur measurements is required.

If \(a>1/2\), then \(b<4\varepsilon^2/\gamma\), so both \(h\) and \(1/\varepsilon^2\) are bounded in terms of \(r\). One copy is necessary for a nonempty alternative. For \(r=1\) compare a product with a single pair having squared Schmidt coefficients \(1-\varepsilon^2,\varepsilon^2\). Their \(N\)-copy trace distance is at most \(\sqrt N\varepsilon\). This proves the fixed-bond theorem.

\section{The price of a cap on coherent measurements}\label{sec:6}

Return to perfect completeness and the worst case over local dimensions for a fixed tree on \(m\) edges. Use a common rank \(r\) and allow a measurement on at most \(t\) fresh copies at a time, retaining only classical data between measurements. Count all copies, allowing feedback and variable measurement sizes. At \textbf{every fixed rank} the optimal total copy order, uniformly in \(m,\varepsilon,t\) for \(t\ge r+1\), is

\[       \Theta_r\left(\max\left\{
       \frac{m^{1-1/r}}{\varepsilon^2},
       \frac{(m/t)^{r-1}}{\varepsilon^{2r}}\right\}\right).         \tag{10}\]

At \(t\le r\) perfect completeness makes testing impossible in the worst case. This gives an interpolation as requested in \href{https://arxiv.org/html/2410.21417}{Lovitz and Lowe, Sections 1.3 and 6}. For example, at rank two the second term is \(m/(t\varepsilon^4)\).

For the upper bound repeat the accepting-span projection on groups of \(t\) copies. The witness proof still applies, with the common tail threshold \(\varepsilon^2/(4m)\) for \(r>1\). Dividing (9) by \(S^2\) bounds the excess squared norm relative to squared overlap by

\[           O_r\left(\sum_{l=1}^r\frac{m^{l-1}}{(t\varepsilon^2)^l}\right)\]

since \(t\ge r+1\). Up to constants depending only on \(r\) this is at most the larger endpoint term. If \(t\le m^{1-1/r}/\varepsilon^2\) the last term dominates and is at least one. Thus rejection costs \(O_r(m^{r-1}/(t\varepsilon^2)^r)\) groups by Cauchy-Schwarz and independent repetitions. For larger \(t\) use groups of order \(m^{1-1/r}/\varepsilon^2\), increasing to \(r+1\) if necessary.

\textbf{Lower bound, including adaptive choices of size.} Put \(z=1-(1-\varepsilon^2)^{1/m}\). Use identical pairs along the tree with one heavy letter and \(L\) equal light letters of total mass \(a=zL/(L-r+1)\), taking \(L\) sufficiently large for \(a^r\le2z^r\) and the first letter to remain heaviest. Each tail is exactly \(z\), so the input is far. A decreasing witness on \(l\) copies needs \(r\) light letters among the first \(l-1\) in decreasing order, since the heavy letter has index one. Even the optimal perfectly complete \(l\)-copy test rejects this product with probability at most \(m\binom{l-1}{r}a^r/r!\), by the accepting subspace argument.

This probability can be charged separately at each measurement. For a fixed transcript its probability is a product of the conditional outcome probabilities on the fresh blocks. On a rejecting transcript this product must vanish on every product of rank-bounded edge pairs, all of which are tree members. Parametrize those edge vectors up to normalization by coefficient matrices \(U_i V_i\) of inner dimension \(r\). Each factor on unnormalized inputs is a real polynomial in the real and imaginary parts of the parameters. Since the product vanishes identically, one factor must vanish identically. For continuous outcomes take probability densities against the sequential reference law obtained by measuring maximally mixed blocks. Positive effect densities exist entrywise in finite dimensions. Use a countable dense set of these products first, then continuity, to obtain the assertion for almost every rejecting transcript. Every alternative law is absolutely continuous against that reference.

Consequently rejection requires some round whose observed effect annihilates all such product powers. At any prefix these effects sum to at most the projector orthogonal to their span. Apply the same \(l\)-copy bound conditionally, and use that \(\binom{l-1}{r}/l\) increases weakly for \(l\ge1\). Summing over the actual sizes on each path gives zero rejection if \(t\le r\), and otherwise at most \(2N/N_*\) with total cap \(N\), where

\[            N_*=\frac{t\,r!}{m\binom{t-1}{r}z^r}.                  \tag{11}\]

Since \(z\asymp\varepsilon^2/m\), combining this with (4) proves (10).

\textbf{Specified dimensions.} In (10) one can replace \(m\) by \(h\) on each specified tree with nonempty far promise. For the upper bound contract vacuous cuts as before. For the lower use the \(b\) embedded pairs above with one heavy and \(r\) equal light letters of total light mass \(a=2r\varepsilon^2/b\). For \(a\le1/2\) this gives tail \(a/r\) per pair and hence a far state. The same argument applies to the parametrized product powers after fixed isometries. At block size \(l\) it bounds rejection by \(b\binom{l-1}{r}a^r/r!\). Since \(b\) is of order \(h\) at fixed rank, summing over blocks gives the second cost in (10). The fixed-bond theorem gives the first. If \(a>1/2\), both costs are bounded in terms of \(r\) alone and at least one copy is needed.

At \(t\le r\) impossibility also persists at every such choice of dimensions. Parametrize sums of \(r\) product vectors over the sites. They are members after normalization. For \(l\le r\) their \(l\)th powers span the full symmetric subspace, by extracting the multilinear coefficient of the power of a linear combination of \(l\) product basis vectors. Thus the same transcript argument forces zero rejection on every input.

\subsection{Keeping the factorial when rank grows}\label{keeping-the-factorial-when-rank-grows}

For \(t\ge d=r+1\), the sharper order \(\Theta(N_*)\) holds with \textbf{absolute constants} when

\[       r\varepsilon^2\le 1,\quad d^2 t m^{1/r} z\le 1/8.           \tag{12}\]

In particular at \(t=r+1\) this gives \(\Theta((r+1)!m^{r-1}/\varepsilon^{2r})\) in this range. For product membership on specified pairs, the wider range \(t m^{1/r} z\le1/8\) suffices without the first condition. We do not claim absolute constants for the full interpolation (10).

\textbf{A single large tail.} On \(t\) letters the probability of a strictly decreasing subsequence of length \(r+1\) is at least

\[        c\,\frac{\binom{t-1}{r}}{r!}
                  \min\{\tau,1/(2t)\}^{r}.                         \tag{13}\]

Put \(u=\min\{\tau,1/(2t)\}\). Suppose the most likely letter has mass at least \(1/2\). Ask for it in the last position and at least \(r\) distinct other letters in the preceding positions. Until enough have appeared, the conditional chance of seeing a new one is at least \(\tau\), since at most \(r\) letters are excluded. Thus the number collected, capped at \(r\), dominates the capped binomial with \(t-1\) trials of probability \(u\), by coupling each trial with a uniform variable. The exactly-\(r\) binomial term is at least \(\binom{t-1}{r}u^r/2\). Given the counts, choose \(r\) distinct nonleading letters by name and one occurrence of each uniformly. Their order is uniform, giving the factor \(1/r!\).

Otherwise ask first for two distinct letters in the first two positions, of probability at least \(1/2\), and then for \(r-1\) more distinct letters by the same argument. This bounds the probability of having at least \(r+1\) different letters by \(\binom{t-2}{r-1}u^{r-1}/4\) from below. Now condition \textbf{only} on counts with enough distinct letters. One uniformly selected occurrence per selected letter is decreasing with probability \(1/(r+1)!\). The extra factorial cost is covered by \(r/((r+1)(t-1)u)\ge1\) in the ratio to (13).

Thus if any original edge has tail at least \(m^{1/r}z\), the \(t\)-copy accepting-span projection rejects with probability at least \(c t/N_*\), since the one-edge test accepts every member. Otherwise each \(\tau_i\) in the truncation is at most \(m^{1/r}z\). Projection on either side of the current cut can only decrease each singular value of the coefficient matrix.

\textbf{Several small tails.} Use the same witness construction, now discarding head directions independently with probabilities \(\min(1,\tau/(d^2\lambda_j))\). Use every positive tail and replace the weight \(\tau\) of each witness by \(\tau^r\) in (8). We still use (5) for its partial contractions. The new overlap satisfies

\[         S=\mathbb E\sum_i\tau_i^r
          \ge m\left(\frac{\varepsilon^2}{m(1+1/d)}\right)^r
          \ge c m z^r .\]

Indeed the expected step loss is at most \((1+1/d)\tau\), so use Jensen, taking zero for unvisited steps. For the last inequality \(mz\le-\log(1-\varepsilon^2)\le\varepsilon^2(1+2\varepsilon^2)\) and \(r\varepsilon^2\le1\).

Set \(A_l=\sum_{|I|=l}\pi_I^2/\lambda_I\). The extension bound still gives \(A_l\le\binom dl^2 l!\tau^{-l}\). For \(l=r\) we need the improvement

\[               A_r\le C r!\,\tau^{-r}.\]

First \(e_d\ge c\tau^r/r!\). If \(\lambda_1\ge1/4\) insist on that letter and apply the extension argument on the rest. Otherwise \(e_2\ge1/16\) since \(e_1\ge1/2\), and extend from there using \(d\tau\le1\). For \(|I|=r\) the ratio \(\pi_I/\lambda_I\) is the mass outside \(I\) divided by \(e_d\). Sum over the \(r\)-subsets of the random \(d\)-set \(J\) in (5) to obtain

\[          A_r\le \frac{1+d(d+1)e_{d+1}/e_d}{e_d}.\]

Indeed the mass inside \(J\) counts once and its complement counts \(d\) times, with expected complementary mass \((d+1)e_{d+1}/e_d\). Since every \((d+1)\)-set uses a tail letter, \(e_{d+1}\le\tau e_d\). The improvement follows from \(d^2\tau\le1\).

To pay for the smaller discard probabilities, independence and the arithmetic-geometric mean inequality give

\[ p_I^{-1}\le 1+\frac{d^2\lambda_I^{1/l}}{l\tau}.\]

For \(p_I<1\) use \(1-\exp(-x)\ge x/(1+x)\) at \(x=\tau\sum_{h\in I}1/\lambda_h\,/d^2\). Thus for \(1\le l\le r\)

\[ \binom dl^2\mathbb E\|Z_l\|^2
 \le A_l+\frac{d^2}{l\tau}\binom dl^{1/l} A_l^{1-1/l}.\]

Use \(\pi_I\le1\) and Holder\textquotesingle s inequality with weights \(\pi_I\). Inserting the two bounds on \(A_l\), and using \((j!)^{1/j}\ge j/e\), gives \(O(r!\tau^{-r})\) at \(l=r\) and \(O((d/l)\binom dl^2 l!\tau^{-l})\) for \(l<r\). At \(l=d\) we have \(1/e_d=O(r!\tau^{-r})\) without any inverse probability loss.

Put \(K=r!/\binom{t-1}r\). After dividing by \(\binom tl\) as in (8), the last two orders \(r,d\) each cost \(O(K\tau^{-r})\). At \(l<r\) the ratio to \(K\tau^{-r}\) is at most a constant times

\[        \frac d l\left(\frac{d}{d-l}\right)^2
                      \frac{(t\tau)^{r-l}}{((r-l)!)^2}.\]

This follows by expanding the binomials and using \((t-1)^{\underline r}/t^{\underline l}\le t^{r-l}\). The sum is bounded since \(d^2t\tau\le1/8\) and \(d/l\le r-l+2\). Therefore (8), now with squared weights \(\tau^{2r}\), is bounded by \(C K S\). Rejection is at least \(S/(S+CK)\ge c t/N_*\) since \(N_*\ge t\) in (12). Repeating on independent groups proves the upper bound.

\textbf{Wider range for products.} For \(t m^{1/r}z\le1/8\) take \(N\) a sufficiently large constant times \(N_*\) rounded up to a multiple of \(t\). Here \(N_*\ge t\) and \(N_*\ge c r^2/\varepsilon^2\) by \(\binom{t-1}{r}\le t^r/r!\) and \(mz\le2\varepsilon^2\). Run \(O(N)\) ordinary two-copy product tests across the given pairs. At distance at least \(1/(100\sqrt N)\) from every unrestricted product they reject with probability at least \(0.99\) by \href{https://arxiv.org/pdf/2201.01824\#page=5}{Soleimanifar and Wright, Theorem 7}. Otherwise consider a nearest unrestricted product. On a far input its squared distance to membership is at least \((1-1/(10r))\varepsilon^2\) on increasing the constant. Thus

\[       \sum_i\min\{\tau_i,1/(2t)\}^r\ \ge\ c\,m z^r\]

for its pair tails. Indeed one capped term suffices. Otherwise \(\sum_i -\log(1-\tau_i)\ge (1-1/(4r))[-\log(1-\varepsilon^2)]\) by the mean value theorem and the product overlap formula. For \(r\ge2\) the function \((1-e^{-x})^r\) is convex for \(0\le x\le\log r\), containing all \(x_i=-\log(1-\tau_i)\) in this case. Jensen and concavity of \(1-e^{-x}\) give the claim, since \((1-1/(4r))^r\) is bounded below. For \(r=1\) simply use \(\sum_i\tau_i\ge\varepsilon^2/2\). Apply (13) independently over the pairs and \(N/t\) fresh groups. Acceptance on the product is at most \(\exp(-cN/N_*)\). The actual \(N\) copies are within \(1/100\) by the pure overlap formula. Both tests accept every member with certainty.

\section{Two-sided error with a measurement cap}\label{sec:7}

\begin{statementblock}{Theorem}{twosided}{Classical feedback between measurements}

With the same worst case over local dimensions, (10) holds even allowing error \(1/3\) on both sides. For \(t\le r\) no dimension-independent copy budget works when

\[       \varepsilon^2\le 1-(1-\gamma_{r+1})^m,\qquad
       \gamma_j=(1-\cos(\pi/j))/j .\]

In particular this applies for every fixed rank at sufficiently small distance or sufficiently many edges. We give an exact existence criterion below for all distances. Dimensions matter. With fixed finite dimensions one-copy tomography always suffices eventually for two-sided error.

\end{statementblock}

The difficulty with reusing the hard pairs above is that a measurement can learn their bases. We show that padding the local spaces makes retaining one secret basis indistinguishable from redrawing it after every measurement. Padding is only used for the lower bound.

\textbf{Fresh rotations.} Let an arbitrary state have \(v\) registers of dimensions \(d_j\). Rotate each register independently by a Haar unitary. Compare using these rotations for all copies to drawing new ones at each block. For any protocol on at most \(N\) copies with classical feedback between blocks the transcript laws have total variation distance at most

\[  1-C_N^{-1}\le \binom N2\sum_{j=1}^v 1/d_j,\qquad
  C_N=\prod_{j=1}^v\prod_{a=0}^{N-1}(1+a/d_j).
                                                               \tag{14}\]

The estimate works for mixed and entangled inputs. The register structure need not coincide with the laboratories.

Here is a proof. Pad to \(N\) with ignored copies. Freeze a transcript, including coins, so that its likelihood given the rotations is a product of block likelihoods. In each register replace the unitary by a square matrix \(G_j\) of independent standard complex Gaussian entries divided by \(\sqrt{d_j}\). Keep the resulting unnormalized weights. For a block of \(u\) copies write \(A\) for its Haar-averaged state. The Gaussian-averaged state is

\[ A\bigotimes_j\mathbb E (G_jG_j^*)^{\otimes u}\preceq C_u A .\]

Indeed right invariance permits averaging the input first, and \(A\) commutes with the tensor powers by Schur-Weyl duality. In dimension \(d\) Wick contraction gives \(\sum_{\pi\in S_u} d^{\#\mathrm{cycles}(\pi)-u}P_\pi\) for the expectation, where \(P_\pi\) permutes slots. The sum of coefficients is \(\prod_{a<u}(1+a/d)\) by insertion of a new letter. This also bounds the operator norm. Apply the inequality either to the entire transcript or separately at every block, since \(\prod C_u\le C_N\) over any partition.

The Gaussian weight with shared matrices dominates the weight with fresh matrices pointwise. Each block probability is a sum of squared moduli of homogeneous holomorphic polynomials in the Gaussian entries, by factoring the input and the effect. For two such polynomials the expectation of the product of squared moduli is at least the product of their expectations. Indeed use symmetric coefficient tensors in standard Gaussian variables. Wick pairings preserving both groups give the product. Each pairing exchanging \(j\) slots in each direction gives the trace of the product of the two positive \(j\)-slot reductions of the coefficient outer products, hence is nonnegative. Iterate on products of polynomials. This is the homogeneous Bombieri inequality in Gaussian norm.

Thus both Haar transcript laws dominate the fresh Gaussian weights divided by \(C_N\). The latter weights before division have mass at least one. At each node summing over the next block gives \(\mathbb E(\operatorname{tr}G\rho G^*)^u\ge1\) by Jensen, where \(G=\bigotimes_j G_j\) and the first moment is one. Integrate backwards over the protocol. For general outcomes take effect densities relative to the conditional laws on maximally mixed blocks, so the same pointwise argument applies almost everywhere. This proves (14).

\subsection{Apply the comparison to the tree}\label{apply-the-comparison-to-the-tree}

Use a pair on every edge as in the leaf argument, with independent rotations of all \(2m\) endpoints in dimension \(d\) each. Group the registers at each vertex. Take \(d\ge 100mN^2+r+1\), so replacing the rotations by fresh ones costs at most \(1/100\) on each promise. The local dimension at degree \(b\) is \(d^b\).

For \(r\ge2\) use the two length-\(r\) grids in the fixed-bond proof with \(a=2\varepsilon^2/(m\gamma_r)\). If \(a>1/2\), both terms in (10) are bounded in terms of \(r\) and one copy is necessary. Otherwise the alternative is far by leaf contraction. In one fresh block of size \(u\) we may first apply the random phases and permutations to each pair for free by Haar invariance. Thus the two conditional answer laws at a common history have distance at most \(m\binom ur a^r\). Coupling up to the first disagreement bounds total variation by

\[             2/100 + m a^r N t^{r-1}/r!.\]

This must be at least \(1/3\). It gives the second term of (10). The unrestricted converse gives the first. At rank one the first already covers the second.

For \(t\le r\) instead use the two length-\((r+1)\) grids directly as squared Schmidt coefficients, without a heavy letter. The first has rank \(r\) and the second has smallest weight \(\gamma_{r+1}\). The leaf argument gives the stated distance. All power sums through degree \(r\) agree. Random phases and permutations now make the two averaged states identical on every fresh block. Only the \(2/100\) comparison error remains, for every proposed budget \(N\).

\subsection{A persistent quantum register}\label{a-persistent-quantum-register}

Even a register of dimension \(q\) retained between all blocks changes the right side of (14) to at most

\[                 16 q N^2\sum_j 1/d_j .                           \tag{15}\]

Here \(q\) may depend on the budget. A block is any instrument on the incoming register and its fresh copies, returning classical data and a new register. No other quantum system persists. Include any final readout. The register starts independently of the hidden rotations.

First compare a single shared rotation with a redraw at one cut between two consecutive groups of blocks. The cut can be chosen as the computation proceeds provided the first group decides when to stop without seeing future systems. Both groups use at most \(N\) copies. Supply each group with \(N\) copies, ignoring unused ones. At the cut alone write the identity channel as

\[                 \mathrm{id}=q\,\mathcal A-(q-1)\mathcal B .\]

For \(q>1\) both channels measure a Haar basis. The first prepares the observed ray and the second the normalized complementary projection. The second Haar moment gives \(\mathcal A(X)=(X+I\operatorname{tr}X)/(q+1)\) and \((q-1)\mathcal B(X)=I\operatorname{tr}X-\mathcal A(X)\). At \(q=1\) only the first term is needed. This is the usual measure-and-prepare method for cutting a quantum wire.

Each term is now a two-block classical-feedback experiment on \(2N\) copies, with unrestricted operations within either group. Apply (14), then the triangle inequality with coefficient sum \(2q-1\). The change in transcript law is at most \(4qN^2\sum_j1/d_j\). This also holds with an arbitrary past and a final continuation supplied independently of the group\textquotesingle s hidden rotations. Condition on the past, include its register as a fixed input, and integrate the continuation into the second measurement.

Split just before the block containing copy \(\lfloor N/2\rfloor+1\), then just after it. Pad a stopped run by ignored one-copy blocks. The label of the crossing block is known before requesting its copies. These two cuts isolate it and leave two groups using at most \(\lfloor N/2\rfloor\) copies each. Recurse on those groups, which now have independent rotations. At each replacement the outside rotations are independent, so the preceding comparison applies, including variable stopping and the outgoing register. At depth \(j\) there are at most \(2^j\) groups of budget at most \(N/2^j\). Summing proves (15). The signed decomposition is used afresh to bound each difference. Multiplying its cost across cuts would lose the conclusion.

Thus the two-sided lower bound in (10) and the small-block impossibility persist for any finite memory dimension set before choosing the physical dimensions. In the pair examples take \(d\ge 3200qmN^2+r+1\). One may even allow memory \(q=o(d)\) as this endpoint dimension grows, for each proposed \(N\). No such statement holds without a memory restriction. On one pair at rank one a register holding one endpoint permits a swap test between successive copies and hence dimension-independent testing at fixed accuracy.

\subsection{Which rank sets the cost?}\label{which-rank-sets-the-cost}

Suppose \(n^5\) edges have rank bound two and \(n^3\) have rank bound three. At fixed small distance the first group sets the unrestricted cost, of order \(n^{5/2}\). With only four copies per measurement the second group sets the cost, of order \(n^6\). The arrangement of these edges is immaterial in the worst case over local dimensions.

\begin{statementblock}{Theorem}{mixed}{Mixed bond dimensions}

Let \(R\) be the largest rank bound and let \(m_s\) count the edges of bound \(s\). For \(0<\varepsilon\le1/4\) and \(t\ge R+1\), the worst-case copy cost over local dimensions, for either error convention, is

\[ \Theta_R\left(\max_{s:\,m_s>0}
    \max\left\{\frac{m_s^{1-1/s}}{\varepsilon^2},
               \frac{(m_s/t)^{s-1}}{\varepsilon^{2s}}\right\}\right).\]

This holds with any finite persistent memory bound fixed before choosing the local dimensions.

\end{statementblock}

For the lower bound, choose one group and place independent hard pairs only on its edges. Every other cut has rank one on the resulting product. Leaf contraction still bounds the overlap, with factor one on the unused edges. Thus for \(s\ge2\) the grid construction and (15) give the lower bound in (10) with \(r=s\) and \(m=m_s\). For \(s=1\) the single pair comparison already gives both terms. We can choose the group attaining the maximum.

For the upper bound, use a common block size \(u\ge R+1\). In the witness proof keep a step of bound \(s\) only if its tail is at least \(\varepsilon^2/(4R m_s)\). Each group loses at most \(\varepsilon^2/(4R)\) in expected overlap, so \(S\ge\varepsilon^2/4\). By (9) the excess squared norm divided by \(S^2\) is at most

\[ C_R\max_{s:\,m_s>0}\max_{1\le l\le s}
          \frac{m_s^{l-1}}{(u\varepsilon^2)^l}.\]

Indeed the last term in the bracket of (9) costs at most a constant depending on \(R\) times the term at \(l=s\). The remaining terms form a geometric progression after inserting the tail floor. Its maximum is at \(l=1\) or \(l=s\).

Let \(B\) be the largest unrestricted term \(m_s^{1-1/s}/\varepsilon^2\). If \(t\ge B\), take \(u=\max\{R+1,\lceil B\rceil\}\). The displayed bound is then \(O_R(1)\), so a constant number of repetitions suffices. Otherwise take \(u=t\). The term at \(l=s\) for a group attaining \(B\) is \((B/t)^s>1\). As in (10), independent repetitions cost at most a constant depending on \(R\) times the displayed bound in blocks. Multiplying by \(t\) gives the claimed copy cost.

For \(1\le t\le R\) a dimension-independent budget is impossible even with two-sided error whenever

\[ \varepsilon^2\le 1-\prod_{s=t}^R(1-\gamma_{s+1})^{m_s}.\]

Use the length-\((s+1)\) grids without a heavy letter on every edge of bound \(s\ge t\), leaving the other edges in product states. The alternative loses the indicated squared overlap by leaf contraction. Every fresh block has identical averages on the two promises, and (15) makes the cost of redrawing the bases arbitrarily small by increasing the dimensions.

\subsection{All promises and the small-block boundary}\label{all-promises-and-the-small-block-boundary}

The same proof gives a quantitative criterion, even when there is no tree. Fix \(v\) sites and two nonempty promises on states, preserved by all local isometries into larger spaces. For block cap \(t\) form the density matrix of size \(D=(t!)^v\)

\[ K(\rho)_{g,h}=D^{-1}\operatorname{tr}(\rho^{\otimes t}U_h^* U_g),
 \quad g,h\in(S_t)^v ,\]

where \(U_g\) permutes the slots independently at each site. Let \(s\) be the infimum across opposite promises of the Bures distance between these matrices. We use the minimum Euclidean distance between unit purifications with common auxiliary space.

\begin{statementblock}{Theorem}{criterion}{Testing with a fixed block cap}

The worst-case two-sided copy cost over finite dimensions is \(\Theta_{v,t}(s^{-2})\), with infinity at zero. Equivalently, finite cost requires and suffices for disjoint closures of the two sets of permutation averages. This remains true for every finite persistent memory bound independent of the local dimensions, by using (15) in place of (14). This criterion does not compute the infimum. The constants need not be small.

\end{statementblock}

For the tree, isometries preserve distance to membership. Compress a proposed approximant back to the old spaces and renormalize. This preserves the rank bounds and cannot decrease a nonzero overlap. When \(t\le r\) and the explicit impossibility above does not apply, \(m\) is bounded in terms of \(r\) alone since \(\varepsilon\le1/4\). Thus the constants here depend only on \(r\) in all remaining cases. In particular one must not infer impossibility for two-sided error merely from the span argument.

\textbf{What can a batch reveal?} Apply \(U_g\) controlled by a uniform superposition of \(g\) and discard the systems. The control has state \(K(\rho)\). Conversely, from this matrix one can simulate the state of \(t\) copies averaged over independent Haar rotations at the sites. To see this decompose the representation as \(\bigoplus_\lambda V_\lambda\otimes W_\lambda\) with the finite group acting irreducibly on \(V_\lambda\) and by identity on \(W_\lambda\). By Schur-Weyl duality the Haar average keeps just the subnormalized reductions \(R_\lambda\) on \(V_\lambda\) and fills each multiplicity space with the maximally mixed state.

Writing \(U^\lambda\) for the irreducible matrices, the vectors with coordinates \(\sqrt{\dim V_\lambda/D}\,U^\lambda_g(i,j)\) indexed by \(g\) are orthonormal as \(\lambda,i,j\) vary, by matrix coefficient orthogonality. In this basis \(K\) has blocks \(I_{V_\lambda}/\dim V_\lambda\otimes R_\lambda\), by expanding its entries. Discard the first index and append the required multiplicity state. This proves the simulation, including shorter batches by partial trace.

Given two candidate inputs pad them into common dimensions so large that (14) is below \(1/100\). Padding does not change \(K\). Any adaptive protocol of total cost \(N\) on the fresh experiment can be simulated using at most \(N\) copies of \(K\), one per nonempty block. The trace distance between the two tensor powers is at most \(\sqrt N\) times their single-copy Bures distance, by taking tensor powers of optimal purifications. Since \(1/3-2/100\) separation is necessary, this proves the lower bound.

\textbf{Estimating a fixed-size matrix.} For completeness we give the adaptive single-copy estimate needed for sufficiency. In fixed dimension \(D\) one can attain Bures error \(O_D(n^{-1/2})\) with probability \(2/3\) using \(O_D(n)\) copies. We give no optimal dependence on \(D\).

Starting with the whole space, estimate the compression of the unknown matrix \(A\) to the remaining space in operator norm to error \(C_D\sqrt{p/n}\), where \(p\) is its trace. Measure the real and imaginary matrix units there, extended by zero, each on \(n\) fresh copies. Each variance is at most \(p\), so Chebyshev and a union bound over the bounded number of conditional tests suffice. Use a top unit eigenvector of the Hermitian estimate as the next basis vector and remove it. In the completed basis put the estimated top eigenvalues on the diagonal of \(B\), flooring them at \(1/n\).

At step \(i\) the true top eigenvalue is at least \(p/D\). Thus \(p\le C'_D B_{ii}\), by absorbing the square-root error or using the floor. Every entry of row \(i\) on or above the diagonal of \(A-B\) is \(O_D(\sqrt{B_{ii}/n})\), since the estimated row has zero off-diagonals in the final basis. Write \(A-B=E+E^*\) with \(E\) upper triangular and half the diagonal. Then \(\operatorname{tr}(E^*B^{-1}E)=O_D(1/n)\). The factor \(Y=\sqrt B+E^*B^{-1/2}\) satisfies

\[        YY^*=A+E^*B^{-1}E,\qquad
        \|Y-\sqrt B\|_F^2=O_D(1/n).\]

Use the same purification distance for positive matrices without normalizing. The distance from \(A\) to \(YY^*\) is \(O_D(n^{-1/2})\) by appending an orthogonal auxiliary block for the positive difference. The distance to \(B\) from \(YY^*\) obeys the same bound using the displayed factors. The triangle inequality follows by aligning the middle purifications by a unitary. Normalizing \(B\) costs at most the distance already incurred, by the reverse triangle inequality on lengths.

Apply this estimate to successive \(t\)-copy controls with \(n=\lceil C''_D/s^2\rceil\) and classify by the nearer closure. This is a fixed test for given promises and positive gap, with no claim of efficient classical evaluation. Compactness and the fact that \(K\) stores every permutation average prove the closure criterion.

\section*{AI use declaration}
The author directed the research. OpenAI coding agents developed
the proofs, compared prior work and drafted the text. Separate AI
readers examined the central arguments. A further reader reconstructed
the spectrum, tree and measurement-size bounds, including the use
of the random-word correspondence~\cite[Lemma 2.7]{ll}. The tree
reading followed a cue about which estimates to check. Another independent AI reader checked the two-sided block and
persistent-memory extension in Section~\ref{sec:7}.
There has been no external peer review or formal verification.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}

\newcommand{\etalchar}[1]{$^{#1}$}
\begin{thebibliography}{PTTW25}

\bibitem[AR24]{bombieri}
J.~M. Aldaz and H.~Render.
\newblock Asymptotic bounds for {Bombieri}'s inequality on products of homogeneous polynomials.
\newblock arXiv:2402.19153, 2024.

\bibitem[BPS23]{wire}
Lukas Brenner, Christophe Piveteau, and David Sutter.
\newblock Optimal wire cutting with classical communication.
\newblock arXiv:2302.03366, 2023.

\bibitem[BST26]{bst}
Ainesh Bakshi, Apoorv~Vikram Singh, and Xinyu Tan.
\newblock {Optimal spectrum estimation}.
\newblock arXiv:2609.30171v1, 2026.

\bibitem[CHL{\etalchar{+}}22]{adaptive}
Sitan Chen, Brice Huang, Jerry Li, Allen Liu, and Mark Sellke.
\newblock When does adaptivity help for quantum state learning?
\newblock arXiv:2206.05265, 2022.

\bibitem[LL24]{ll}
Benjamin Lovitz and Angus Lowe.
\newblock Nearly tight bounds for testing tree tensor network states.
\newblock arXiv:2410.21417, 2024.

\bibitem[OW15a]{owlearn}
Ryan O'Donnell and John Wright.
\newblock {Efficient quantum tomography}.
\newblock arXiv:1508.01907, 2015.

\bibitem[OW15b]{owtest}
Ryan O'Donnell and John Wright.
\newblock {Quantum Spectrum Testing}.
\newblock arXiv:1501.05028, 2015.

\bibitem[OW16]{ow}
Ryan O'Donnell and John Wright.
\newblock {Efficient quantum tomography II}.
\newblock arXiv:1612.00034, 2016.

\bibitem[PSTW26]{pstw}
Angelos Pelecanos, Jack Spilecki, Ewin Tang, and John Wright.
\newblock {The Keyl-Werner algorithm is not optimal for spectrum estimation}.
\newblock arXiv:2607.27117v1, 2026.

\bibitem[PTTW25]{pttw}
Angelos Pelecanos, Xinyu Tan, Ewin Tang, and John Wright.
\newblock {Beating full state tomography for unentangled spectrum estimation}.
\newblock arXiv:2504.02785v1, 2025.

\bibitem[SW22]{swtest}
Mehdi Soleimanifar and John Wright.
\newblock Testing matrix product states.
\newblock arXiv:2201.01824, 2022.

\bibitem[TS26]{memory}
Ye~Tao and Hong Shen.
\newblock Structural lower bounds for quantum property estimation with persistent memory.
\newblock arXiv:2611.05792, 2026.

\bibitem[Wan26]{wang}
Qisheng Wang.
\newblock {A Unified Complexity Framework for Quantum Property Testing}.
\newblock arXiv:2608.02600v4, 2026.

\end{thebibliography}
\end{document}